\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A nonclassical Rosenthal basis},
  pdfauthor={AI-generated research draft}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\lab}{\mathcal L}
\newcommand{\W}{\mathcal W}
\newcommand{\cF}{\mathcal F}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\ee}{\mathrm e}

\title[A nonclassical Rosenthal basis]{A nonclassical Rosenthal basis}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 21, 2026}

\begin{document}
\begin{abstract}
We construct a normalized $1$-subsymmetric basis such that every
normalized block sequence has a subsequence equivalent to the basis.
Its fundamental function tends to infinity more slowly than every
positive power. The upper estimate holds for the whole block sequence.
For the lower estimate we use a penalty on finite norming trees which
detects simultaneous growth in several subtrees.
\end{abstract}
\maketitle

\section{Introduction}

A normalized Schauder basis $(e_i)$ is a \emph{Rosenthal basis} if
each normalized block sequence of $(e_i)$ has a subsequence equivalent
to $(e_i)$. Here a block sequence consists of finitely supported nonzero
vectors with $\max\supp x_i<\min\supp x_{i+1}$. Rosenthal asked whether
such a basis must be equivalent to the unit vector basis of $c_0$ or
$\ell_p$ for some $1\le p<\infty$ \cite[Problem~1]{FPR}.
Zippin~\cite{Z} proved this under the stronger hypothesis that every
normalized block sequence is itself equivalent to $(e_i)$.

Suppose $(e_i)$ is normalized and $1$-subsymmetric, so that increasing
changes of indices and coordinatewise changes of phase preserve the
norm. The argument of Ferenczi, Pelczar and Rosendal
\cite[Theorem~1]{FPR} gives the same conclusion if there is a
constant $K\ge1$ such that, for every normalized block $x$, every
sequence of successive copies of $x$ has a subsequence
$K$-equivalent to~$(e_i)$.

Indeed, choose $\varepsilon>0$ with $(1+\varepsilon)^2\le2$. By
Krivine's theorem \cite[Lemma~2]{FPR}, for some fixed $p\in[1,\infty]$
and each $k$ there are $k$ successive copies of a block that are
$(1+\varepsilon)$-equivalent to the unit vector basis of $\ell_p^k$.
Dividing by their common norm gives $2$-equivalence. Repeat the
normalized block infinitely often. By spreading, the first $k$ terms
of the subsequence given by the hypothesis are still $2$-equivalent
to the basis of $\ell_p^k$. Thus $(e_i)_{i=1}^k$ is $2K$-equivalent
to that basis for all $k$, giving the conclusion with $c_0$ if
$p=\infty$. For complex scalars, apply the argument in the closed
real span of $(e_i)$ and use phase invariance.

\begin{theorem}\label{main}
There is a normalized $1$-subsymmetric basis $(e_i)$ of a Banach
space $X$ over either scalar field with the following properties.
\begin{enumerate}
\item For every normalized block sequence $(x_i)$ there is a
subsequence $(x_{n_i})$ and a number $b>0$ such that
\[
 b\norm{\sum_i a_i e_i}\le \norm{\sum_i a_i x_{n_i}}
 \le 25\norm{\sum_i a_i e_i}
\]
for every finitely supported scalar sequence $(a_i)$. The upper
estimate also holds for $(x_i)$.
\item Writing $\varphi(n)=\|\sum_{i=1}^n e_i\|$, we have
\[
 \lim_{n\to\infty}\varphi(n)=\infty,\qquad
 \lim_{n\to\infty} n^{-\varepsilon}\varphi(n)=0
 \quad(\varepsilon>0).
\]
\end{enumerate}
In particular the answer to Rosenthal's question is negative.
\end{theorem}

The dependence of $b$ on the block sequence is essential. In fact,
for each $m$ consider successive copies of
$\varphi(m)^{-1}\sum_{i=1}^{m}e_i$. By spreading, the sum of any
$k$ of these copies has norm $\varphi(km)/\varphi(m)$. A common
lower constant would therefore give
\[
 \varphi(km)\ge b\varphi(k)\varphi(m)\qquad(k,m\ge1).
\]
Choose $k$ so that $b\varphi(k)>1$. Iteration gives
$\varphi(k^r)\ge (b\varphi(k))^r$ for every $r\ge1$, contrary
to part~{\rm(2)}.

To obtain a lower estimate we replace the leaves of a tree by trees
whose values on the respective blocks are bounded below by a
fixed positive number.
If the root labels tend to infinity, we can pass to a subsequence
for which the label sets lie in successive finite intervals. A difficulty
arises if in passing to a limit the labels at every fixed depth stay
bounded. We reduce the weight of a node whenever many of its children
have labels in common intervals at many different scales. This forces
a contraction at every node of such a limit. On the other hand,
substituting trees with successive ranges of labels changes this
weight very little. Both facts follow from counting intervals.

The upper estimate uses a different feature of the same penalty. When
several successive children are replaced by one coordinate, the part
of the penalty coming from those children is available to estimate
their contribution. We give the details in Section~\ref{sec:upper}.

\section{The norming trees}

All logarithms are natural. We use finite rooted ordered trees. The
leaves are distinct coordinate functionals $e_j^*$ in their natural
order. We identify a tree $T$ with its positive functional when
evaluating it, but retain the tree when computing labels and weights.
Write $\lab(T)$ for the set of integer labels of its internal nodes.
A leaf has no label.

An internal node has an integer label $h\ge100$ and $d$ successive
children $T_1,\ldots,T_d$, where $1\le d\le \lfloor\ee^{h^2}\rfloor$.
Every internal child has label at least $h^2$. The parameters on the
edges to the children satisfy
\[
 0<p_i\le \ee^{-h},\qquad \sum_{i=1}^d p_i\le1 .
\]
Put
\[
 c_h(t)=t\sqrt{\frac{\log(1/t)}h}\quad(0<t\le1),\qquad c_h(0)=0.
\]
We write $c_i=c_h(p_i)$ at the node in question.

For $s\ge1$ put $L_s=(3s)^s$. Call a nonempty set
$S\subset\{1,\ldots,d\}$ of cardinality $s$ \emph{admissible} if
$\max_{i\in S}p_i\le2\min_{i\in S}p_i$ and there are $L_s$ successive
nonempty finite intervals $I_1<\cdots<I_{L_s}$ of integers such that
\[
 I_j\cap\lab(T_i)\ne\varnothing
       \qquad(i\in S,\ 1\le j\le L_s).
\]
In particular a leaf cannot belong to such a set of children.
Write $\lambda_h(s)=\min\{1,s/h^3\}$ for $s\ge0$. Define
\begin{equation}\label{rank}
 R=\max_{\cF}\sum_{S\in\cF}\lambda_h(|S|)\sum_{i\in S}c_i ,
 \qquad D=1+\sum_{i=1}^d p_i+4R,
\end{equation}
where $\cF$ ranges over families of pairwise disjoint admissible
sets, including the empty family. The intervals for different sets
are chosen independently. The functional at this node is
\begin{equation}\label{node}
 T=\frac1D\sum_{i=1}^d c_i T_i .
\end{equation}
The parameters $p_i$ and the label $h$ are part of the tree and need
not be recovered from the functional.

Let $\W$ be the family of all these trees, including single leaves.
For $x\in c_{00}$ put
\[
 \|x\|=\sup_{T\in\W} T(|x|),\qquad
 |x|=\sum_j |x(j)|e_j .
\]
The following bounds will be used repeatedly.
\begin{equation}\label{elementary}
 p_i\le c_i\le\ee^{-h},\qquad \sum_i c_i\le\sqrt h .
\end{equation}
Indeed, $c_h$ is increasing on $(0,\ee^{-h}]$. For $P=\sum_i p_i$,
Cauchy--Schwarz and concavity give
\[
 \left(\sum_i c_i\right)^2
 \le \frac{P}{h}\sum_i p_i\log(1/p_i)
 \le \frac{P^2}{h}\log(d/P)\le h .
\]
For the last inequality use $d\le\ee^{h^2}$ and the monotonicity of
$t^2(h^2+\log(1/t))$ on $(0,1]$.

Each leaf coefficient is at most one. Hence
$\|x\|_\infty\le\|x\|\le\|x\|_1$, and the displayed supremum defines
a norm. Deleting leaves and then removing empty subtrees, without
contracting unary nodes, can only increase the coefficients of the
remaining leaves. In fact the parameters of surviving edges are
unchanged and every admissible family after deletion was admissible
before deletion. We can therefore restrict the supremum for a nonzero
$x$ to trees supported on $\supp x$. Increasing relabellings of leaf
coordinates preserve the rules in both directions. The unit vectors
form a normalized $1$-unconditional spreading basis of the completion
$X$.

\begin{proposition}\label{fundamental}
The fundamental function of $(e_i)$ satisfies part~{\rm(2)} of
Theorem~\ref{main}.
\end{proposition}
\begin{proof}
For $d=\lfloor\ee^{h^2}\rfloor$ take $d$ leaves under a single root
of label $h$, with $p_i=1/d$. Here $R=0$, so that
$\varphi(d)\ge\frac12\sqrt{\log(d)/h}$. This tends to infinity and
$\varphi$ is nondecreasing.

Fix $r>1$. At a node of label $h$ we have
\[
 \sum_i(c_i/D)^r\le\ee^{-(r-1)h}\sqrt h .
\]
The right hand side is at most one for all sufficiently large $h$.
Since the children have disjoint supports and labels increase along
branches, induction gives
\[
 \sup_{T\in\W}\sum_j T(e_j)^r
 \le \prod_{h=100}^\infty
       \max\{1,\ee^{-(r-1)h}\sqrt h\}<\infty .
\]
H\"older's inequality now yields $\varphi(n)\le C_r n^{1-1/r}$.
Take $1-1/r<\varepsilon$.
\end{proof}

\section{The lower estimate}

\begin{lemma}\label{graft}
Replace some leaves of a tree $T$ by trees with successive ranges
of labels, in leaf order. Suppose that the new tree $T'$ satisfies
the label and support requirements. Keep all old parameters.
At each old node of label $h$ the two values in \eqref{rank} satisfy
\[
 R'\le R+3h^{-5/2}.
\]
Consequently the product of the edge weights along any path from
the root to an old leaf position decreases by at most a fixed factor.
\end{lemma}

\begin{proof}
Fix an old node and an admissible set $S$ in the new tree at that
node. Write $s=|S|$. For each $i\in S$, the labels added below child
$i$ lie in an interval $J_i$, with the nonempty $J_i$ successive.
This follows by taking the smallest interval containing all labels
added below that child. Of the $L_s$ witnessing intervals, at most
$s-1$ can meet two or more of the $J_i$. Indeed, each such interval
crosses a gap between consecutive nonempty $J_i$, and no two can
cross the same gap.

For $s\ge2$ it follows that on at least $(L_s-s+1)/s$ of the
witnessing intervals the old label sets of all the children in
$S\setminus\{i_0\}$ meet the interval, for one and the same $i_0$.
Here one may omit any child when all the old label sets meet the
interval. Since $(L_s-s+1)/s\ge L_{s-1}$, the remaining set is
admissible in the old tree. For $s=1$ discard the set.

The numbers $c_i$ on $S$ differ by a factor at most two, by the
monotonicity of $c_h(t)$ and of $t/c_h(t)$ in the range in use.
With $C_S=\sum_{i\in S}c_i$, the loss is at most
\[
 (\lambda_h(s)-\lambda_h(s-1))C_S+
       \lambda_h(s-1)\frac{2C_S}{s}
 \le \frac{3C_S}{h^3}.
\]
Apply this to a maximizing family for $R'$. The remaining sets are
still disjoint. Summing and using \eqref{elementary} proves the
first assertion. Thus $D'\le (1+12h^{-5/2})D$. The ratio of the
new product to the old one is at least
\begin{equation}\label{gamma}
 \gamma=\prod_{h=100}^{\infty}(1+12h^{-5/2})^{-1}>0 ,
\end{equation}
since no label occurs twice along a path.
\end{proof}

\begin{lemma}\label{escape}
Let $(x_n)$ be a normalized positive block sequence with
$\|x_n\|_\infty\to0$. On a subsequence there are trees $U_n$
supported on $\supp x_n$ with root labels tending to infinity and
$\inf_n U_n(x_n)>0$.
\end{lemma}

\begin{proof}
Choose trees $T_n$ supported on $\supp x_n$ with $T_n(x_n)>1/2$.
Index the nodes by finite strings of positive integers, starting with
the empty string. Passing to a diagonal subsequence, we obtain the
following alternatives at the root and recursively at each position
reached in the procedure.
\begin{enumerate}
\item the node is a leaf eventually,
\item the node is internal and its label tends to infinity,
\item the node is internal with an eventually constant label and
an eventually constant number of children.
\end{enumerate}
Continue only in the third case. This is possible since at a fixed
label the number of children is bounded. We may also suppose that
the evaluations of the subtrees on $x_n$ converge at all positions
so obtained. Denote the limits by $a_v\in[0,1]$. At a leaf the
limit is zero.

If $a_v>0$ in the second case, the subtrees at $v$ give the
conclusion. Suppose otherwise. Call a position in the third case
fixed. Whenever a fixed position has only finitely many fixed
descendants, its limit is zero by backwards induction, using the
bound one for the edge weights.

Fix a position of the third kind with label $h$. Let $A$ be the set
of its children which are fixed and have infinitely many fixed
descendants. Below each of these children the fixed labels are
unbounded, by finite branching and the growth of the labels. Hence,
for all sufficiently large $n$, there are $L_{|A|}$ successive
intervals meeting the label sets of all these child subtrees, if
$A\ne\varnothing$. Indeed, choose one fixed label in each subtree
above the preceding interval, take the interval spanned by the
chosen labels, and repeat. Only finitely many fixed positions are
used. The same intervals, or an initial segment of them, work
simultaneously for all nonempty subsets of $A$.

For each such $n$, group the indices in $A$ according to
\[
 2^{-k-1}\ee^{-h}<p_i\le 2^{-k}\ee^{-h},\qquad k=0,1,\ldots .
\]
Each group of at least $h^3$ elements contributes its full sum of
$c_i$ to a single admissible family. All smaller groups together
have sum at most
\[
 h^3\ee^{-h}\sum_{k\ge0}2^{-k}
           \sqrt{1+k(\log 2)/h}\le4h^3\ee^{-h}<1/4 .
\]
Thus $\sum_{i\in A}c_i\le R+1/4\le D/4$. The other children have
limit zero. If $a$ is the supremum of all $a_v$, formula
\eqref{node} gives $a_v\le a/4$ at every fixed position. This also
holds at the remaining positions, whose limits are zero. It follows
that $a=0$, contradicting the choice of the roots.
\end{proof}

\begin{proposition}\label{lower}
Every normalized block sequence admits a subsequence which
dominates $(e_i)$.
\end{proposition}
\begin{proof}
By unconditionality we may take the blocks and the scalars positive.
If on a subsequence $\|x_n\|_\infty\ge b>0$, select one coordinate
of size at least $b$ in each block and use the spreading property.
Otherwise apply Lemma~\ref{escape}. Relabel the subsequence so that
$U_i(x_i)\ge\delta>0$, the sets $\lab(U_i)$ are successive, and
the root labels $H_i$ satisfy
\[
 \sum_i\ee^{-\sqrt{H_i}}<1/4 .
\]
This choice is possible since each tree is finite.

Given $a=\sum a_i e_i\ne0$ of finite support with $a_i\ge0$, choose
a tree $T$ supported on $\supp a$ with $T(a)>3\|a\|/4$.
At leaf $i$ attach $U_i$ if the parent label $h$ satisfies
$h^2\le H_i$. If $T$ is a single leaf, attach the corresponding
tree without restriction. At an incompatible position just use
one coordinate of $x_i$ as a leaf. By \eqref{elementary} the old
coefficient there was at most $\ee^{-h}\le\ee^{-\sqrt{H_i}}$.
The total omitted part of $T(a)$ is at most $\|a\|_\infty/4$.
Evaluating the new tree and applying Lemma~\ref{graft} gives
\[
 \norm{\sum_i a_i x_i}\ge
 \gamma\delta\big(T(a)-\|a\|_\infty/4\big)
 \ge \tfrac12\gamma\delta\|a\| .
\]
\end{proof}

\section{An upper estimate for arbitrary blocks}\label{sec:upper}

For $B\subset\{1,\ldots,d\}$ write $R(B)$ for \eqref{rank} with
only subsets of $B$ allowed, keeping the original parameters and
child trees. In particular $R(\varnothing)=0$. Then
\begin{equation}\label{add}
 R\ge \sum_j R(B_j)
\end{equation}
for pairwise disjoint $B_j$, by taking the union of the families.

\begin{lemma}\label{group}
At a node of label $h$, let $B$ be a nonempty set of children and
$P=\sum_{i\in B}p_i$. For every $x\ge0$ of norm at most one,
\begin{equation}\label{local}
 \sum_{i\in B} c_i T_i(x)
 \le c_h(P)+3P+4R(B).
\end{equation}
\end{lemma}
\begin{proof}
Set $q_i=p_i/P$. The inequality $\sqrt{u+v}\le\sqrt u+\sqrt v$
gives
\[
 c_i\le q_i c_h(P)+P c_h(q_i).
\]
The first terms contribute at most $c_h(P)$. On the set where
$q_i>\ee^{-h}$ we have $c_h(q_i)\le q_i$. The remaining children
can be put under a node of the same label $h$ with parameters $q_i$.
If there are no such children their contribution is zero. Otherwise
let $R_q$ be the value of \eqref{rank} for this new node. Since
$\sum q_i\le1$ on the retained indices, the sum of
$c_h(q_i)T_i(x)$ over them is at most $2+4R_q$.
Every admissible set for this node is admissible in $B$ since
ratios of parameters are unchanged. Also $P c_h(q_i)\le c_i$.
Thus $P R_q\le R(B)$, which proves \eqref{local}.
\end{proof}

We describe how to apply the lemma when a block cuts through the
supports of several subtrees. Let $x_1<\cdots<x_n$ be positive
normalized blocks and $a=\sum_{j=1}^n a_j e_j$, $a_j\ge0$. Fix a
tree $T$ supported on the union of their supports. Give each leaf
the index $j$ of the block containing its coordinate. These indices
are nondecreasing. All references to parts of a block in what follows
concern its leaves in $T$.

For a node $v$ let $T_v$ be its subtree and $w_v$ the product of
the factors $c_i/D$ on the path from the root to $v$, with
$w_{\rm root}=1$. We will select one part for each index $j$ which
occurs. The contribution of a set of leaves of index $j$ means the
sum of their terms in $T(\sum_j a_jx_j)$, including the factor $a_j$.

If there is just one leaf of index $j$, select that leaf. Otherwise
let $v$ be the lowest common ancestor of the leaves of index $j$.
They meet at least two children of $v$. The children consisting
entirely of leaves of index $j$ form one consecutive group, possibly
empty. There are at most two further children meeting $j$, one at
each end. In each of these children $u$, the leaves of index $j$
form a proper initial or final segment. Split this segment into the
group of whole children of $u$ which it contains and the part in
the one remaining child of $u$ which it meets, if any.

This gives at most five nonempty parts. Select a nonempty part
of largest contribution, resolving ties arbitrarily. The selected
part is of one of the following three types.
\begin{enumerate}
\item[(i)] A single leaf in the one-leaf case.
\item[(ii)] A group $B$ of whole children at a node $v$, possibly
one level below the lowest common ancestor.
\item[(iii)] A part in one child of $u$, where $u$ is itself a
child of the lowest common ancestor $v$.
\end{enumerate}
In (iii) we record the part on the edge from $v$ to $u$. If $v$ has
label $h$ and $u$ is its $i$th child, the contribution is bounded by
\begin{equation}\label{end}
 w_v\,\frac{c_i}{D}\,\ee^{-h^2}a_j .
\end{equation}
Indeed, $u$ has label at least $h^2$ and the next edge has weight
at most $\ee^{-h^2}$, by \eqref{elementary}. The remaining subtree
has value at most one on $x_j$. On any given edge at most two parts
are recorded, since only the first and last indices of $u$ can also
occur outside it.

\begin{lemma}\label{compress}
For the selection above, the sum of the selected contributions is
at most $5\|a\|$.
\end{lemma}

\begin{proof}
Assign (i) to its leaf, (ii) to the node at which the group was
taken, and (iii) to the parent of the edge on which it was recorded.
For a node $v$ let $J_v$ be the set of indices assigned to nodes of
$T_v$, including $v$ itself. Let $F_v$ be the sum of their selected
contributions divided by $w_v$. Thus a part recorded on an edge to
a child is counted at the parent and is excluded from the child's
sum. A child in a selected whole group has no assignments below it
and no part recorded on its incoming edge, since all its leaves
have the same index and each index is used only once.

Set
\[
 K_h=4+2\sum_{k=h}^{\infty}\ee^{-k^2}\quad(h\ge100).
\]
We prove by induction up the tree that for $J_v\ne\varnothing$
there is a tree $G_v$ on a subset of $J_v$ with
$\lab(G_v)\subset\lab(T_v)$ and
\begin{equation}\label{ind}
 F_v\le K_h G_v(a)
\end{equation}
if $v$ has label $h$. At a leaf the estimate holds with constant
one by taking the coordinate functional of its assigned index.
A node with no assignments has $F_v=0$ and requires no tree.

Fix an internal node $v$ with $J_v\ne\varnothing$. Use the notation
of \eqref{node}. Let $\mathcal B$ be the disjoint groups of
type~(ii) assigned at $v$, and write $j(B)$ for their indices,
$P_B=\sum_{i\in B}p_i$. Call $B$ small if $P_B\le\ee^{-h}$ and
large otherwise. Put $A=\{1,\ldots,d\}\setminus\bigcup\mathcal B$.
For $i\in A$ write $u_i$ for the child and $E_i$ for the indices
recorded on the edge to $u_i$. By \eqref{end}, after multiplying
$F_v$ by $D$, the terms from this child and edge are at most
\[
 c_i\left(F_{u_i}+\ee^{-h^2}\sum_{j\in E_i}a_j\right).
\]
For each $i\in A$ choose the largest value $y_i$ among
$G_{u_i}(a)$, when defined, and $a_j$ for $j\in E_i$.
Use the corresponding tree or coordinate functional, and omit the
slot if there is no choice, setting $y_i=0$. The induction hypothesis
gives $F_{u_i}\le K_{h^2}y_i$, since $K_k$ decreases with $k$ and
an internal child has label at least $h^2$. Since $|E_i|\le2$ and
$K_{h^2}+2\ee^{-h^2}\le K_h$, the last display is bounded by
$K_h c_i y_i$.

By Lemma~\ref{group}, a small group contributes to $D F_v$ at most
\[
 \big(4c_h(P_B)+4R(B)\big)a_{j(B)},
\]
since $P_B\le c_h(P_B)$. A large group contributes at most
$4(P_B+R(B))a_{j(B)}$, since $c_h(P_B)\le P_B$.
Set
\[
 \begin{split}
 H&=1+\sum_{i\in A}p_i+\sum_{B\ {\rm small}}P_B+4R(A),\\
 V&=\sum_{i\in A}c_i y_i+
          \sum_{B\ {\rm small}}c_h(P_B)a_{j(B)},\qquad
 M=\max_{j\in J_v}a_j .
 \end{split}
\]
By \eqref{add},
\[
 D-H\ge\sum_{B\ {\rm large}}P_B+4\sum_{B\in\mathcal B}R(B).
\]
It follows from the preceding bounds and $K_h\ge4$ that
\begin{equation}\label{convex}
 D F_v\le K_h\big(V+(D-H)M\big).
\end{equation}

To estimate $V$, keep the chosen trees in $A$ with the original
$p_i$, replace each small group by the leaf of index $j(B)$ with
parameter $P_B$, and drop the large groups. These choices are
successive. Indeed, each retained index has a witnessing leaf in
the original child or group. No index occurs in two slots, since
each index has a single assignment. The number of
children and the sum of the parameters have not increased.
Each internal child has root label at least $h^2$, since its labels
come from the corresponding old subtree. The new value of $R$ is
at most $R(A)$, as the new leaves have empty label set. Thus if
any slots remain, the tree made with root label $h$ has value at
least $V/H$ on $a$. If none remain then $V=0$.

Finally take the better of this tree, when present, and a single
coordinate attaining $M$. Both have labels contained in
$\lab(T_v)$. By \eqref{convex} and $0<H\le D$,
\[
 \frac{F_v}{K_h}\le \frac{H}{D}\frac{V}{H}
              +\left(1-\frac{H}{D}\right)M
 \le \max\{V/H,M\}.
\]
This proves \eqref{ind}. Applying the estimate at the root and using $K_h<5$
finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Each index contributes at most five times the contribution selected
for it. By Lemma~\ref{compress},
\[
 T\left(\sum_{j=1}^n a_jx_j\right)\le25\|a\|.
\]
Taking the supremum gives the upper estimate since the tree may
be restricted to the union of the supports. Absolute values give
the assertion for arbitrary scalars and blocks. Proposition~\ref{lower}
supplies the lower estimate on a subsequence and
Proposition~\ref{fundamental} excludes all the classical bases.
\end{proof}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to providing the
prompts. The author contributed no original mathematical work or text.

\end{document}